\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=24mm,bottom=25mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,xcolor,fancyhdr}
\usepackage{microtype}
\definecolor{ink}{HTML}{15334A}
\definecolor{accent}{HTML}{036A6B}
\definecolor{dim}{HTML}{425D69}
\usepackage[colorlinks=true,urlcolor=accent,linkcolor=accent,pdfauthor={Gabriel Arellano},pdftitle={A uniform entry bound for peaceable queens on odd boards}]{hyperref}
\newcommand{\sect}[2]{\par{\color{ink}\sffamily\bfseries\Large \textcolor{accent}{#1}\quad #2}\par\vspace{2pt}}
\newcommand{\lead}[1]{\textbf{\color{accent}#1.}\enspace}
\newcommand{\Z}{\mathbb Z}

\newcommand{\D}{D_1}

\newcommand{\cut}{B_1}
\newcommand{\boxeq}[1]{\boxed{\displaystyle #1}}
\newcommand{\src}[2]{\href{https://github.com/jasondavies/peaceable-queens-odd/blob/fba941bc102544564ea50765f372f6a75a95ec51/paper/main.tex\#L#1}{#2}}
\newcommand{\repo}[2]{\href{https://github.com/gabrielareto/queens-lab/blob/408a893d8cb2b8b7f25e4e8f56a60e99d596acd4/#1}{#2}}
\newcommand{\smallhdr}[1]{\par\medskip{\sffamily\bfseries\large\color{ink}#1}\par}
\begin{document}
{\color{ink}\sffamily\bfseries\fontsize{23}{26}\selectfont
A uniform entry bound for peaceable queens on odd boards\par}
{\sffamily\color{dim}Gabriel Arellano\quad\textbullet\quad
\href{https://github.com/gabrielareto/queens-lab/issues}{Correspondence and corrections}\quad\textbullet\quad AI contributions in \S6\par}
\vspace{3pt}
\lead{Abstract}For every odd side $n\ge5\cdot10^{28}$, we construct two peaceable armies meeting the quantitative hypothesis of Davies's Proposition 5.1. A fixed integer basis controls the losses in both colours. Lean verifies this construction. Invoking Davies's written reduction then gives his exact integer program and the surplus bound of two throughout this range.

\smallhdr{The question}
On the ordinary $n\times n$ board, each of two colours may occupy a set of cells. No row, column, sum diagonal or difference diagonal may contain both colours. Within a colour there is no restriction. Write $M(n)$ for the largest common army size (OEIS A250000) and $A(n)$ for the largest size against an army of size $M(n)$ when $M(n)>0$ (A308632). Set $A(n)=0$ if $M(n)=0$. Trimming the larger army shows that $M(n)$ is also the maximum size of the smaller army.

Davies [1, \S10] asks how early his exact integer program applies. His Proposition 5.1 gives a sufficient criterion. Write $X=\sqrt n$. Let $t$ be the largest real zero of
\[
 P(z)=z^6+134z^5-1101z^4+556z^3+3703z^2-1698z-27.
\]
Use the constants of [1, (1.1), (1.2), (4.1)], evaluated at $t$,
\begin{align*}
 \D&=7t^6+450t^5-2357t^4+2312t^3+1345t^2-186t-3,\\
 \xi&=\sqrt{\frac{\D}{12t^2P'(t)}},\qquad
 \kappa=-\frac{(t^2-1)(t^4-46t^3+120t^2-26t-1)}{2\D},\\
 T(n)&=\frac{7n^2}{48}-\frac{n}{24t}-\xi\kappa X.
\end{align*}
For odd $n$ the numerical hypothesis in question is that for some $h_0\ge0$,
\begin{equation}
 M(n)\ge T(n)-h_0,\qquad X\ge10^9(h_0+200\,000).
 \label{eq:test}
\end{equation}

\lead{Theorem 1 (verified in Lean)}
For every odd integer $n\ge5\cdot10^{28}$, both inequalities in \eqref{eq:test} hold with
\[
 \boxeq{h_0=16\,600+\frac{31\sqrt n}{10^{12}}.}
\]
In fact one placement supports both army sizes at least $T(n)-h_0$.

\lead{Corollary 2 (using Davies, Proposition 5.1, p.~14)}
Throughout this range the integer program of [1, Proposition 5.1] gives $M(n)$ exactly, and $A(n)-M(n)\le2$. This answers part of the threshold question. The upper bound uses [1] and lies outside the formal proof of Theorem 1.

\newpage
\sect{1}{Counting two armies in a common placement}
Take $n\ge1000$ and integer cuts $H,A,\cut,C,S,L,I,J,K,R$. Use integer cell coordinates $0\le x,y<n$. Label the following lines white and all remaining lines black.
\[
\begin{array}{ll}
x\in[0,A)\cup[\cut,C), & y\in[0,H),\\
x+y<S, & y-x\in[-n,L)\cup[I,J)\cup[K,R).
\end{array}
\]
Fill each cell whose four labels agree. This gives two peaceable armies, of sizes $C_+,C_-$. Here $A$ is a cut, distinct from the function $A(n)$. We work in the following window, with entries in the first two lines expressed as fractions of $n$:
\begin{align*}
 A/n&\in[.24,.26],\quad \cut/n,H/n\in[.49,.51],\quad C/n\in[.74,.76],\\
 L/n&\in[-.35,-.32],\quad R/n\in[.32,.35],\quad S/n\in[.98,1.02],\\
 S-2\cut&\le I\le H-\cut<J\le 2H-S<K\le0 .
\end{align*}

\lead{A counting identity}
Put $f(u)=2u(u+1)$ and $p(u)=u^2-(u\bmod 2)$ for integer $u$. In this window the counts satisfy
\begin{align*}
4C_+={}&4AH-f(H-R)-f(A+K-1)+f(A+J-1)\\
 &-f(A+I-1)+f(S-\cut)-f(S-C)-p(S-2\cut-L+1),\\[2pt]
4C_-={}& f(\cut-H+K-1)-f(\cut-H+J-1)-p(S+K-2H)\\
 &+ f(n-A-R)-f(n-\cut-R)-p(S-2A-R+1)\\
 &+4(n-C)(n-H+I-J+K)-f(n-C)-f(n+L-H-1).
\end{align*}
Here is a way to derive and check the identities. Let $F(d,m)$ count nonnegative integer pairs under $x+y<m$ and $y-x<d$. The layer $x+y=s$ contributes
$\min(s+1,\max(0,\lfloor(s+d+1)/2\rfloor))$. Summing gives, for $m\ge0$,
\[
 F(d,m)=
 \begin{cases}
 m(m+1)/2-U((m-d)_+),& d\ge0,\\
 U((m+d-1)_+),& d<0,
 \end{cases}
 \quad U(v)=\lfloor(v+1)^2/4\rfloor.
\]
For $x\ge a,y\ge b$ below thresholds $s,d$ on the two diagonals, substitute $F(d+a-b,(s-a-b)_+)$. Subtract at the upper and lower bounds on each coordinate and diagonal. For instance, the second white column interval contributes $f(S-\cut)-f(S-C)-p(S-2\cut-L+1)$ to $4C_+$. The other three column intervals yield the remaining terms above. The companion proof checks the endpoint inequalities symbolically.

\lead{One-sided bound}
Replace $p(u)$ by $u^2$ in these formulas. Every occurrence has a minus sign, so the resulting quadratics $Q_+,Q_-$ satisfy $4C_\sigma\ge Q_\sigma$ simultaneously. This is the only loss in replacing the cell counts by polynomials.

\newpage
\sect{2}{A fixed basis for nine integer choices}
Write $z=(h,a,b,c,m,l,r,i,j,g)$, with $g=1/2$. Recover the cuts by
\begin{align*}
 (H,A,\cut,C)&=(n/2+h,n/4+a,n/2+b,3n/4+c),\\
 (L,R)&=(-n/3+1/2+l,n/3+1/2+r),\\
 (I,J,K)&=(H-\cut-i+1/2,H-\cut+j+1/2,m+1/2+i+j),\\
 S&=n-h-3a+2b-3c+3m-2l-2r .
\end{align*}
A bar denotes the first nine coordinates of any ten-vector. The condition $\bar z\in\phi+\Z^9$ with
\[
\phi=(-n/2,-n/4,-n/2,-3n/4,-1/2,n/3-1/2,-n/3-1/2,1/2,-1/2)
\]
makes all cuts integers for odd $n$. In particular the constant in $S$ in integer coordinates is $(7n+1)/2$. The system uses the ordinary steps of [1, \S5.1].

\lead{Target}
Put $\tau=\xi X$. We round near $\tau v$, where $v=V(t)/\D$. The rows below specify each coordinate of $V$ in ascending powers from $1$ to $t^6$, in the order of $z$. This is the direction from [1, \S4] in our coordinates.
\[
\begin{pmatrix}
3&150&1169&788&-395&-154&7\\
0&45&-1645&910&-702&277&-5\\
-3&-204&-671&580&-1445&632&-9\\
0&63&695&-578&-466&291&-5\\
0&18&1998&-608&576&-418&2\\
-3&-224&3147&-1960&995&-392&5\\
-3&-256&443&1208&115&-392&5\\
6&342&-464&-384&10&42&0\\
-3&-168&403&-40&-197&-16&21\\
0&0&0&0&0&0&0
\end{pmatrix}.
\]

\lead{Rounding rule}
Use the following matrix $B$ of determinant one, and the fixed translation $d=(0,61632952116455/10^{14},0,0,0,0,0,0,0,1)$:
\[
B=
\begin{pmatrix}
-6&32&22&-27&-69&-78&8&-10&80\\
-21&40&27&-22&-27&-49&14&6&29\\
8&10&-43&-22&87&49&46&26&32\\
-13&45&21&58&13&-44&-46&-18&-31\\
-64&32&52&7&-76&-65&-41&-10&-48\\
42&0&39&0&5&-3&23&24&-37\\
-1&0&1&0&0&1&1&-2&1\\
0&-1&-1&0&0&0&1&1&0\\
0&0&1&1&0&-1&0&-1&1
\end{pmatrix}.
\]
Solve $\lambda B=\tau\bar v-\phi+\bar d/2$ in row coordinates. Round each $\lambda_k$ to a nearest integer $a_k'$ and set $\bar z=\phi+a'B$. Append a zero to every row of $B$ to obtain $b_1,\ldots,b_9$ and put $b_{10}=d$. Then
\begin{equation}
 z=\tau v+y,\qquad 2y=\sum_{k=1}^{10} e_k b_k,\qquad
 e_k=2(a'_k-\lambda_k)\ (k\le9),\quad e_{10}=1 .
 \label{eq:box}
\end{equation}
Thus $|e_k|\le1$. The last coefficient is fixed and gives $y_g=1/2$.

\newpage
\sect{3}{Checking the placement and the two losses}
Lean verifies the estimates needed in the proof from the board definitions. Section 4 also reports tighter bounds from a separate rational calculation.

\lead{Location of the cuts}
Set $a_0=668664678341511715832801637426826$. The values of $P$ at $a_0/10^{32}$ and $(a_0+1)/10^{32}$ have signs $-$ and $+$, respectively. All nonconstant coefficients of $P(6+u)$ are positive. Thus the enclosed root is the largest real one. Interval evaluation gives $\D,P'(t)>0$, $1/10\le\xi\le149/1000$ and
\[
 \|1000\bar v-c_0\|_\infty\le1/2,\quad
 c_0=(-722,766,1828,885,-1623,-1213,-1562,167,476).
\]
The column sums of absolute values of the ten $b_k$ are at most $290$, so $\|y\|_\infty\le145$. Choose an integer $v_0$ within one of $\tau$. Then $v_0\ge10^6$, $n\ge10^4v_0$ and $|1000\bar z_j-(c_0)_jv_0|\le2v_0$ for every $j$. Substitution gives the window in Section 1. One finite check is to use each vertex $\bar z=(c_0\pm2)v_0/1000$, with independent signs. Each affine margin is positive at $(n,v_0)=(10^{10},10^6)$ and nondecreasing along $(1,0)$ and $(10^4,1)$. These rays cover the whole parameter range from that vertex.

\lead{Expansion}
For $\sigma=+1,-1$ let $H_\sigma$ be the symmetric matrix defined by substitution in the polynomials of Section 1,
\[
 Q_\sigma=7n^2/12+\sigma n/6+z^\top H_\sigma z+c_\sigma,\qquad
 (c_+,c_-)=(1,1/2).
\]
Here vectors in quadratic forms are columns. To recover the matrix, set $n=0$, subtract $c_\sigma$ and homogenize the resulting quadratic in $\bar z$ by replacing every linear term by $2g$ times itself and the constant by $4g^2$ times itself. Expansion at general $n$ gives the displayed identity for $g=1/2$.

Let $\gamma=(H_+-H_-)v/2$, $q_\sigma=(1+\sigma t)/(2t)$ and let $e_g$ be the last unit vector. Two identities explain why a single basis works for both colours:
\begin{align}
 V^\top H_\sigma V &=-2(\sigma t^2+t)\D P'(t), \label{eq:constant}\\
 2H_\sigma v &=4q_\sigma\gamma-8\kappa e_g . \label{eq:gradient}
\end{align}
They can be verified by multiplying \eqref{eq:gradient} by $t\D$ and reducing the polynomial differences in both identities modulo $P$. The two scalar and twenty coordinate remainders vanish. Since $\tau^2=n\D/(12t^2P'(t))$, \eqref{eq:constant} cancels the colour-dependent linear term in $n$. Since $y_g=1/2$, \eqref{eq:gradient} contributes $-4\kappa\tau$ as well as a multiple of the common linear form $\ell=2\gamma^\top y$. Dropping $c_\sigma>0$ now gives
\begin{equation}
 4C_\sigma\ge4T(n)+2\tau q_\sigma\ell+y^\top H_\sigma y .
 \label{eq:key}
\end{equation}

\newpage
\sect{4}{Proof of Theorem 1}
For each colour set $G^\sigma_{ij}=b_i^\top H_\sigma b_j$. The following three bounds use only the displayed data. The middle column gives rational upper bounds rounded upwards. The last column gives the looser bounds used in Lean.
\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & Independent check & Proof bound\\ \midrule
$10^{12}\sum_i|\gamma^\top b_i|$ & $695.683$ & $700$\\[2pt]
$\big(\sum_{i\ne j}|G^+_{ij}|+\sum_i(-G^+_{ii})_+\big)/4$ & $66\,012.166$ & $66\,400$\\[2pt]
$\big(\sum_{i\ne j}|G^-_{ij}|+\sum_i(-G^-_{ii})_+\big)/4$ & $65\,880.115$ & $66\,400$\\
\bottomrule
\end{tabular}
\end{center}
For the first line, bound the polynomial $\D\gamma^\top b_i$ termwise over the rational interval of Section 3, using the lower endpoint for positive coefficients in a lower bound and the upper endpoint for negative ones. Reverse those choices for the upper bound. Divide the larger absolute endpoint by the lower bound on $\D$. The last two lines use rational operations only. The off-diagonal sums run over ordered pairs.

By \eqref{eq:box} the first line gives $|\ell|\le700/10^{12}$. For the quadratic term we may discard each positive diagonal coefficient multiplying $e_i^2$, and use $|e_ie_j|\le1$ on the remaining terms. This gives $y^\top H_\sigma y\ge-66\,400$. Also $|q_\sigma|\le115/200$ and $\tau\le149X/1000$, so $2000\tau|q_\sigma|\le172X$. Hence \eqref{eq:key} yields
\[
 C_\sigma\ \ge\ T(n)-\frac{66\,400}{4}
        -\frac{172\cdot700}{4000}\frac{X}{10^{12}}
 \ \ge\ T(n)-16\,600-\frac{31X}{10^{12}}.
\]
The two inequalities hold for the same choice of cuts. Trim to the smaller count to obtain $M(n)\ge T(n)-h_0$. Finally $X\ge223\,600\,000\,000\,000$ gives $969X\ge216\,600\cdot10^{12}$, which is exactly the second inequality in \eqref{eq:test} for this $h_0$. \hfill$\square$

\smallhdr{Why a fixed basis helps}
Independent rounding in the original coordinates bounds the displacement but leaves a linear term multiplied by $X$. The rows of $B$ were chosen to have small projections on $\gamma$, while keeping the summed quadratic costs moderate. The rational translation also compensates for the compulsory half-step in $g$. Only these verified properties of the basis enter the proof.

Davies [1, \S6.2] instead balances a quadratic cost of order $L_0^2$ against a linear cost of order $XL_0^{-5}$ with $L_0=n^{1/14}$. His $O(n^{1/7})$ loss has better asymptotic order. The fixed basis gives a small enough coefficient of $\sqrt n$ to pass \eqref{eq:test} uniformly much earlier.
\newpage
\sect{5}{What follows from the construction}
\lead{Proof of Corollary 2}
In Davies's notation $a(n)=M(n)$ and $b(n)=A(n)$. His \src{831-L835}{equation (4.5)} asks for both army sizes at least $T(n)-h_0$, with $h_0\ge0$ and $X\ge10^9(h_0+200\,000)$. By Theorem 1 these inequalities hold for any pair whose smaller size is $M(n)$. Applying \src{1052-L1064}{Proposition 5.1} of [1] gives
\[
 M(n)=\max_{(\mathbf z,\eta)\ {\rm admissible}}
 \min\left(\left\lfloor\frac{W_0+B_0}{2}\right\rfloor,
           \left\lfloor\frac{W_0+2B_0}{3}\right\rfloor\right),
 \qquad A(n)-M(n)\le2 .
\]
The domain and counts here are precisely [1, (5.1)--(5.6)], including the four parity offsets. The maximization is over Davies's full domain. Our ordinary steps provide a lower bound on the board, without assuming that our particular cuts maximize this program or satisfy its extra admissibility conditions. \hfill$\square$

\lead{Scope}
Davies's \src{196-L212}{Theorem 1.4} states a uniform threshold of $10^{168}$ for several conclusions together. His example at $10^{30}+1$ is individual. His Proposition 8.3 uses $5\cdot10^{28}$ with the extra condition $D(n)\le1/32$. Our result concerns every odd side from $5\cdot10^{28}$ for the exact reduction and the gap bound. The numerical criterion alone requires $X\ge2\cdot10^{14}$, hence $n\ge4\cdot10^{28}$. This lower limit applies to the criterion. It need not apply to the formula itself.

The argument proves neither an improved running-time threshold nor success of the original solver's particular doubling schedule [1, \S7]. The conjecture for all sizes remains open. The novelty claim is limited to the uniform construction and its application to the published sufficient test.

\smallhdr{A shorter route to the surplus bound alone}
Write $M=M(n)>0$. If an army of size $M$ coexists with one of size at least $M+3$, trim the latter to $M+3$. After either choice of orientation, the two counts $W,B$ satisfy
\[
  W+B=2M+3,\qquad W+2B\ge3M+3.
\]
To reach a contradiction it is sufficient to prove two geometric statements, for a common notion of admissibility.

\lead{Packing}For every $h\ge0$ satisfying \eqref{eq:test} in place of $h_0$, start from this placement and produce one admissible pair of counts $(w,b)$ satisfying $w+b\ge 2M+2$ and $w+2b\ge3M+3$. Both inequalities must hold for the same pair. The first requires one unit less than the initial total.

\lead{Realization}For every pair $(w,b)$ satisfying the chosen admissibility predicate, realize two armies of the common size
\[
 s=\min\bigl(\lfloor(w+b)/2\rfloor,\lfloor(w+2b)/3\rfloor\bigr).
\]
For the pair supplied by packing, $s\ge M+1$, contradicting the definition of $M$. The conditional implication is proved in the companion library. In [1] the geometric inputs use localization, admissibility and (5.8) in \S\S4--5.4, and the exchange of two difference labels in \S5.3. They remain to be formalized here. This argument alone gives no formula for the optimum.

\newpage
\sect{6}{Using the Lean proof}
The \href{https://github.com/gabrielareto/queens-lab/tree/408a893d8cb2b8b7f25e4e8f56a60e99d596acd4}{Lean 4.37.1 package} is fixed at revision \texttt{408a893d8cb2} of \texttt{gabrielareto/queens-lab}. The \repo{Challenge.lean}{reference statement} spells out the algebraic parameters, integer diagonal comparisons and both counts. Its single placeholder specifies the question for Comparator. The \repo{Solution.lean}{proved module} does not import it. The comparison target is \texttt{OddQueens.entry\_bound}, the board form of Theorem 1, including a positive scale and existence of the largest root. All declaration names below are in \texttt{OddQueens}.

\smallhdr{What a client can import}
\lead{Theorem 1}Import \repo{OddQueens/Bridge.lean}{\texttt{OddQueens.Bridge}}. The theorems \texttt{parameters\_iff} and \texttt{target\_eq} identify the root, scales and $T(n)$. For any real threshold, \texttt{min\_iff} identifies the maximum common size with joint feasibility at that threshold. Theorem \texttt{uniform} supplies \eqref{eq:test} and \texttt{on\_board} supplies both armies. No result from Davies is a formal premise here.

\lead{Conditional application}Import \repo{OddQueens/Join.lean}{\texttt{OddQueens.Join}}. The theorem \texttt{surplus\_of\_packing} takes a predicate on pairs of counts and the two proofs on p.~6. Its conclusion \texttt{DaviesSurplusAt} can also be supplied directly. Theorem \texttt{large\_odd\_of\_surplus} combines it with our construction. The \repo{Example.lean}{client examples} compile with these inputs as explicit arguments.

\lead{All sizes}Given that surplus input for all large odd sides, the theorem \texttt{all\_iff\_remaining} leaves all positive even sides and the positive odd sides below $5\cdot10^{28}$. The theorem \texttt{transport} accepts other definitions of the two sequences with pointwise equality proofs. Davies's separate paper [3] gives written results for even sides. Neither paper is imported. Proving the missing odd input alone would leave the other ranges to settle.

\smallhdr{Contributions and verification}
Gabriel Arellano chose the problem, prioritized preserving integer quotas in a geometric construction, required independent checks, and maintains the project. OpenAI systems (ChatGPT and Codex, including GPT-6 for the release) developed the mathematical argument, basis, numerical certificates, Lean proofs and text. Separate AI agents reviewed the sources, statement and calculations. The maintainer reports that he has personally checked and understood no part of the proof. No human peer review is claimed.

\smallhdr{References and software}
{\small
[1] Jason Davies. \href{https://hexagonmath.org/2612.03110v1}{\emph{Peaceable Queens on Odd Squares}}. Hexagon 2612.03110v1, 2026, pp.~1--2, 11, 14--18, 29--30 and 36. \href{https://github.com/jasondavies/peaceable-queens-odd/tree/fba941bc102544564ea50765f372f6a75a95ec51}{Source and partial Lean formalization}.

[2] OEIS Foundation. \href{https://oeis.org/A250000}{A250000} and \href{https://oeis.org/A308632}{A308632}, including Dmitry Kamenetsky's conjecture of 14 October 2019. Board definitions adapted from \href{https://github.com/lefttosolve2/open-math-agents/blob/7015513b9c6aa44e39623c0c71906424d4e3ddb0/statements/oeis-a308632.lean}{Sudharsan Rajendiran}. Elementary extremum lemmas adapted from \href{https://github.com/mrkombat/peaceable-queens/blob/6fd7f1553ffe6263df394ebb2b551cdf7440a363/lean/Board.lean}{Anton Nazarov}.

[3] Jason Davies. \href{https://hexagonmath.org/2612.03100v1}{\emph{Peaceable Queens on Even Squares}}. Hexagon 2612.03100v1, 2026, Theorem 1.1 and Table 1, pp.~1--2.

[4] Gabriel Arellano (maintainer). \href{https://github.com/gabrielareto/queens-lab/tree/main/results/odd-queens}{\emph{Queens Lab. Odd boards}}, 2027. Source, rational checks, proof coverage and revision history. The note is distributed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The Lean package is distributed under Apache-2.0.}
\end{document}